\pdftrailerid{}
\documentclass[12pt,oneside]{article}
\usepackage[paperwidth=7.5in,paperheight=10in,textwidth=5.32in,textheight=7.72in,headheight=16pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,booktabs,microtype,xcolor}
\usepackage{fancyhdr}
\definecolor{ocean}{RGB}{16,55,80}
\definecolor{cedar}{RGB}{5,93,88}
\usepackage[unicode,bookmarksnumbered,colorlinks=true,linkcolor=ocean,urlcolor=cedar,citecolor=cedar]{hyperref}
\hypersetup{pdftitle={Hypergraph discrepancy at prescribed sizes and finite jumps in density thresholds},pdfauthor={David Ganz}}
\fancypagestyle{body}{
\fancyhf{}
\fancyhead[L]{\small\sffamily\color{ocean}David Ganz}
\fancyhead[R]{\small\sffamily\color{ocean}Discrepancy at prescribed sizes}
\fancyfoot[C]{\small\sffamily\thepage}
}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\newtheorem{remark}[thm]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}

\newcommand{\C}{\mathcal C}

\newcommand{\J}{\mathcal J}

\newcommand{\T}{\mathcal T}
\newcommand{\ee}{\mathrm e}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\dlink}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{\vspace{-1.4em}\bfseries\color{ocean}Hypergraph discrepancy at\\prescribed sizes and finite jumps\\in density thresholds}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Colour every $t$-subset of an $n$-element set red or blue. For a prescribed size $m$, minimize the largest absolute difference between the two edge counts on $m$ vertices. For fixed $t\ge2$ write $h=\min(m,n-m)$. If $h\ge t$, the answer has order
\[
 \min\{h^t,\ h^{(t+1)/2}\sqrt{\log(n/h)}\}.
\]
One colouring achieves the upper bounds simultaneously at every size. The error stays bounded when fewer than $t$ vertices are omitted.

The proof combines a lower tail estimate for random signed boxes with interpolation on a fixed layer. For the upper bound we round fractional edge weights while bounding every link error and all linear combinations of link errors under a common probability law. The first bounds hold throughout the support and the second are subgaussian.

For fixed $n$, let the threshold be the least $m$ for which one colouring guarantees each colour density at least $\alpha$ on every set of size at least $m$. As $\alpha$ ranges over $(0,1/2)$ this threshold has order $n$ distinct discontinuities. We locate them at both ends of the size range, determine the threshold up to constant factors for densities approaching balance, and extend the estimates to any fixed number of colours.
\end{abstract}
\clearpage
\tableofcontents

\section{Introduction}\label{sec:intro}

Colour the pairs of $n$ vertices and ask how close one can keep the two edge counts on \emph{every} set of $m$ vertices. At $m$ near $n/2$ the answer is on the scale $n^{3/2}$. At $m=n$ the answer is zero or one. At $m=n-1$ one can still keep the difference at most two. The last bound follows from the existence of a graph of given size with degrees differing by at most one. What scale connects these examples?

For general uniformity there is a second issue. A colouring that controls one prescribed size need not be nearly optimal at another. Independent signs keep the fluctuations small on sets of at most half the vertices, yet the imbalance on the entire vertex set alone is typically of order the square root of the number of edges. Balancing that single count leaves the degree errors uncontrolled. Deleting more vertices reveals further levels of incidence counts.

We give a uniform estimate and obtain it with a common colouring. We then use a local comparison between two consecutive sizes to study a finite version of a density question of Erd\H{o}s \cite[pp.~21--22]{Erdos90}. This application distinguishes how many distinct values occur from how large the threshold is at each fixed density. Even an estimate up to constant factors for the threshold at \emph{all} densities would allow long plateaux unless one controls the size of the individual changes.

\subsection{The discrepancy profile}

Write $[n]=\{1,\ldots,n\}$ and $\T=\binom{[n]}t$. For any real array $x=(x_e)_{e\in\T}$ put
\[
 D_x(X)=\sum_{e\in\binom Xt}x_e,\qquad
 M_m(x)=\max_{X\in\binom{[n]}m}|D_x(X)|.
\]
Use $+1$ for red and $-1$ for blue. Our first object is
\[
 B_m=B_m(n,t)=\min_{x\in\{-1,1\}^{\T}}M_m(x).
\]
Fix $t\ge2$ and $n\ge t$. Unless stated otherwise, logarithms are natural. Define
\begin{equation}\label{eq:H}
 H(u)=\min\{u^t,\ u^{(t+1)/2}\sqrt{\log(n/u)}\},
 \qquad 0<u\le n/2 .
\end{equation}
We use $\ll_t$, $\gg_t$ and $\asymp_t$ for inequalities up to positive factors depending only on $t$. All size parameters are integers unless the context indicates otherwise.

\begin{thm}[All sizes]\label{thm:profile}
For $t\le m\le n-t$ and $h=\min(m,n-m)$,
\begin{equation}\label{eq:profile}
                  B_m\asymp_t H(h).
\end{equation}
For $0\le n-m<t$ we have $B_m\ll_t1$. There is one signing $x$ satisfying all the upper bounds at once.
\end{thm}

In particular $B_m\asymp_t B_{n-m}$ when both indices are at least $t$. This is a statement about optimal values. For an individual signing there is no such symmetry. Giving all edges the same sign produces the ratio $\binom mt/\binom{n-m}t$, which can be arbitrarily large.

Here is the estimate in two instructive regimes. In the first, $m$ and $n-m$ are both comparable to $n$. The discrepancy is of order $n^{(t+1)/2}$. In the second, $k=n-m$ tends to infinity with $k^{t-1}\le\log(n/k)$. The discrepancy is of order $k^t$, even though the number of edges in a typical test is of order $n^t$. The smaller side of the partition governs both regimes.

\subsection{The finite threshold}

For $0\le\alpha\le1/2$, let $F(n,\alpha)$ be the smallest integer $1\le m\le n+1$ for which there exists a colouring such that, for every $X\subseteq[n]$ with $|X|\ge m$, each colour occurs on at least
\[
                         \alpha\binom{|X|}t
\]
edges of $X$. We take the requirement at $n+1$ to be vacuous. The suppressed uniformity $t$ is fixed. For $m\ge t$ put
\begin{equation}\label{eq:normalized}
 d_m=\frac{B_m}{\binom mt},\qquad q_m=\frac{1-d_m}{2}.
\end{equation}
Then $q_m$ is the largest density that can be guaranteed for both colours on all $m$-sets. By averaging, the same guarantee holds on all larger sets for the very same colouring. Consequently, for $m\ge t$,
\begin{equation}\label{eq:inverse}
               F(n,\alpha)\le m\quad\Longleftrightarrow\quad
               \alpha\le q_m.
\end{equation}
The $q_m$ are nondecreasing. Write $\J_n$ for the set of discontinuities of $F(n,\cdot)$ in $(0,1/2)$. Repeated occurrences of a density are counted once.

\begin{thm}[Finite jumps]\label{thm:jumps}
For fixed $t\ge2$ we have
\[
 |\J_n|\asymp_t n.
\]
For each fixed $0<a<b<1/2$,
\[
 |\J_n\cap(a,b)|\asymp_{a,b,t}(\log n)^{1/(t-1)} .
\]
The total count uses only the estimates proved here. The assertion on a fixed interval also uses the almost monochromatic set theorem of Mubayi \cite[Corollary~3]{Mubayi}.
\end{thm}

The difference between these orders comes from a concentration of jumps very close to $1/2$. Section~\ref{sec:scales} identifies whole ranges in which a positive proportion of the size indices give distinct jumps. For instance, there are constants $c_t,C_t>0$ such that order $n$ different jumps have
\[
          c_t n^{-(t-1)/2}\le \tfrac12-\alpha
                 \le C_t n^{-(t-1)/2}.
\]
There are additional scales much closer to balance. To resolve them, a bound sensitive to the number of \emph{omitted} vertices is indispensable.

\subsection{Main steps}

First, in an arbitrary signed array we select a small Cartesian product with a large sum. The key lower tail estimate has two ranges. For moderate deviations we divide the selected last-coordinate indices into groups and choose signs independently. For larger deviations we use the freedom to choose the indices themselves. This gives the correct transition even below the logarithmic size range.

Second, we recover such a product sum from signed counts at one prescribed size. On the smaller side the required averaging polynomial is evaluated beyond its sampling interval. A binomial factor exactly compensates for the resulting growth. On the larger side the same product sum is a mixed difference of counts on complements.

Third, we construct a probability distribution on roundings of a fractional vector. Every point of its support satisfies bounded errors on the rows of a sparse matrix. In addition, each linear combination of the \emph{row errors} has a subgaussian tail at the Euclidean scale of its coefficients, up to a factor depending on column sparsity. The rows we use are indexed by subsets of a single edge. Inclusion--exclusion then reduces a test on $n-k$ vertices to only $O_t((1+k)^t)$ rows. This reduction is the reason that the probability estimate sees the small parameter $k$.

Finally, a different interpolation, at one point just outside the available sizes, shows
\[
 d_{m+1}\le d_m\le
       \left(1+\frac{C_t}{\min(m,n-m)}\right)d_{m+1}
\]
away from the endpoints. Each strict step can now account for only a limited portion of a macroscopic change in the normalized discrepancy. Section~\ref{sec:inverse} also describes the inverse threshold as the requested density tends to $1/2$.

\section{Earlier results and the role of exact size}\label{sec:related}

\subsection{From maximum imbalance to a single layer}

Erd\H{o}s and Spencer \cite{ES,ESbook} studied the imbalance obtained by taking a subset of vertices in a signed complete graph or hypergraph. For the graph problem, the order $n^{3/2}$ of the maximum unavoidable imbalance is the basic example. Their estimates on smaller vertex sets retain a logarithm depending on the available sampling range. In a related problem Erd\H{o}s, Goldberg, Pach and Spencer \cite{EGPS} prescribed half the vertices and measured discrepancy from the edge count predicted by the actual density. The latter normalization allows sparse graphs. Here we prescribe the target density before choosing the edges.

Bollob\'as and Scott \cite{BS} distinguish the positive and negative sides of discrepancy. Their work on intersections \cite{Intersections} gives a broader framework in which one places two weighted hypergraphs on a common set of vertices. Overlap with an $m$-vertex clique and isolated vertices gives an induced count of the kind considered here. Taking the maximum over copies of that clique is different from counting all induced copies of a fixed isomorphism type. For discrepancies of the latter counts see Yu \cite{Yu}.

A close antecedent for the lower bound is Kang, Patel and Regts \cite[Theorem~4]{KPR}. For an $r$-graph $G$ and a target $p$ in $(0,1)$ they use
\[
          e(G[S])-p\binom{|S|}r .
\]
Their maximum absolute discrepancy over $|S|\le u$ is bounded below by a constant times
\[
      \min(p,1-p)\,u^{(r+1)/2}\sqrt{\log(n/u)}
\]
for $u$ at least a suitable constant times $\log n$. Their proof passes through crossing edges between parts and uses inclusion--exclusion. They also discuss the earlier hypergraph exercise in Chapter~7 of \cite{ESbook}. We use the crossing-edge reduction on both sides of the middle layer. Our signed sampling estimate covers, in particular, the interval between powers $(\log n)^{1/(r-1)}$ and $\log n$ when $r>2$. Our upper and lower bounds concern a prescribed size up to $n-r$.

There is another reason to distinguish the parameter $m$ from a size bound. When $m$ is close to $n$, the maximum over sets of size \emph{at most} $m$ still sees sets of size $\lfloor n/2\rfloor$. Thus it is at least of order $n^{(t+1)/2}$. The minimum possible discrepancy at exactly $m$ can be bounded independently of $n$ in the same situation.

\subsection{Density and near-monochromatic sets}

Erd\H{o}s \cite{Erdos90} asked about changes in the order of a Ramsey function as the prescribed colour density varies. This is the question commonly recorded as Erd\H{o}s problem~161, also discussed in \cite[pp.~2--3]{Mubayi}. The order at fixed density involves a different limiting operation from the one defining $\J_n$. Conlon, Fox and Sudakov studied almost monochromatic sets in \cite{CFSramsey,CFS}. Their result for triples gives the sharp square-root logarithmic order for each fixed positive density below $1/2$. Mubayi \cite{Mubayi} obtains the exponent $1/(t-1)$ in every fixed uniformity from a theorem on blow-ups. The latter theorem develops a question of R\"odl and Schacht \cite{RS} about large partite subhypergraphs.

The choice between a strict and a weak inequality at the density threshold is consequential at zero. With our weak convention $F(n,0)=1$. If both colours must occur even at zero, the function there is the inverse diagonal Ramsey threshold. Nothing in our finite jump count decides whether that threshold for triples is $o(\sqrt{\log n})$. On the open interval the two conventions have the same discontinuity locations, as we will check.

A further distinction concerns the type of balance being requested. In the quasi-Ramsey problem of Erd\H{o}s and Pach \cite{EP}, minimum degree inside a selected set is central. The difference between a prescribed size and a lower bound on size also arises in that problem \cite{KPPR}. Here a single linear statistic counts all the edges of a colour inside the test set. It lends itself to interpolation because averaging over a layer gives inclusion probabilities of bounded degree.

\subsection{Rounding and discrepancy of set systems}

The incidence matrix with rows indexed by $m$-sets and columns by $t$-sets belongs to the classical family of inclusion matrices studied by Gottlieb \cite{Gottlieb}. Its column support can be huge. The matrix that we actually round has rows indexed by $A\subseteq[n]$ with $|A|\le t$, and columns indexed by $e\in\T$. Its entries are $\one_{\{A\subseteq e\}}$. Every column has exactly $2^t$ ones. This change of matrix permits the use of floating variables in the sense of Beck and Fiala \cite{BF}. We also use the linear discrepancy viewpoint of rounding arbitrary fractional vectors \cite{LSV} and the recursive colour splitting of Doerr and Srivastav \cite{DS}.

Several established methods give one part of the required control. Banaszczyk's vector balancing theorem \cite{Bana} bounds many linear tests at once by considering a convex body of large Gaussian measure. Subgaussian formulations and constructions are developed by Dadush, Garg, Lovett and Nikolov \cite{DGLN} and by Bansal, Dadush, Garg and Lovett \cite{BDGL}. Applied to the columns above, a subgaussian bound on the resulting vector gives the square-root term of \eqref{eq:H} by a union bound. A coordinatewise bound independent of $n$ gives the other term by summation. The latter bound alone follows already from \cite{BF}. Recent work on the Koml\'os problem by Guo, Fang and Lu \cite{GFL,GFLalg} and Karingula and Lovett \cite{KL} gives much stronger dependence on the column norm for coordinatewise control than we need.

Combining a hard error guarantee with concentration is also the aim of Bansal's generalization of iterated rounding \cite{Bansal}. There is a useful distinction between measuring the length of a test on the variables and measuring it on the rows. The sum over all edges avoiding a fixed $k$-set has a coefficient vector on the variables of squared length $\binom{n-k}t$. Its expression on the link rows has a coefficient vector of squared length $\sum_{i=0}^t\binom ki$. The latter may be smaller by a factor growing as a power of $n$. We prove the row version needed here by a compact minimization argument. The common distribution in Section~\ref{sec:round} supplies both hard bounds and exponential moments. We do not require an efficient sampling algorithm.

\section{Large sums on small boxes}\label{sec:box}

We prove the lower bound in two stages. The first stage is independent of any relation between array entries, including symmetry. In fact we allow arbitrary real entries bounded away from zero. This will permit an application to biased colourings.

\subsection{A sampling estimate}

Let $d\ge1$ and $1\le s\le N$. For each $j\in[d]$ take a uniform $s$-element subset $S_j$ of $[N]$. Assign independent equiprobable signs $\epsilon_{j,i}$ to its members, using independent random choices in different coordinates. For a real array $a$ indexed by $[N]^d$ set
\begin{equation}\label{eq:Z}
 Z=\sum_{(i_1,\ldots,i_d)\in S_1\times\cdots\times S_d}
             a_{i_1,\ldots,i_d}\prod_{j=1}^d\epsilon_{j,i_j}.
\end{equation}
An entry receives the product of the signs on its indices. The $s^d$ summands use just $ds$ random signs and have strong dependencies.

\begin{lem}[Signed sampling]\label{lem:sample}
For every $d\ge0$ there are constants $a_d>0$ and $A_d\ge1$ with the following property. Suppose all entries have absolute value at least one. For integer $p$ satisfying
\[
           1\le p\le s^d,\qquad N\ge4s\exp(A_dp/s),
\]
we have
\begin{equation}\label{eq:tail}
          \Prob\{|Z|\ge a_d\sqrt{p s^d}\}\ge\exp(-A_dp).
\end{equation}
For $d=0$ use a single deterministic entry.
\end{lem}

The large permissible range of $p$ is essential. At its upper end the event in \eqref{eq:tail} asks for a fixed fraction of the full box volume when the entries are signs. This is made possible by sampling the index sets as well as assigning the signs.

\begin{proof}
For $d=0$ take $a_0=A_0=1$. Suppose that the assertion holds in dimension $d-1$. Choose the first $d-1$ index sets and their signs. For $i\in[N]$ let $z_i$ be the resulting sum on the slice whose last index is $i$. Thus
\[
                         Z=\sum_{i\in S_d}\epsilon_{d,i}z_i .
\]
Put
\[
 r=\lceil p/s\rceil,\qquad q=\exp(-A_{d-1}r),\qquad
 \tau=a_{d-1}\sqrt{r s^{d-1}}.
\]
We have $r\le s^{d-1}$ and $r\le p$. Taking $A_d\ge A_{d-1}$ ensures the size hypothesis of the induction for each slice. Call an index good if $|z_i|\ge\tau$. Each index has probability at least $q$ of being good. These events can be dependent, even identical.

We will use the fact that a random variable $U$ in $[0,L]$ with mean at least $qL$ satisfies
\begin{equation}\label{eq:elementary}
                 \Prob\{U\ge qL/2\}\ge q/2 .
\end{equation}
Indeed its mean is at most $qL/2+L\Prob\{U\ge qL/2\}$.

\smallskip
\noindent\textbf{Case $p\le s$.}
Here $r=1$ and $q$ is a constant depending only on the preceding dimension. Draw $S_d$ but do not yet assign its signs. By independence of the last sampling from the first $d-1$ choices, the number $u$ of good indices in $S_d$ has expectation at least $qs$. By \eqref{eq:elementary}, with probability at least $q/2$ we have $u\ge qs/2$.

Fix such a realization. Put $g=\min(p,u)$ and partition the $u$ good indices into $g$ groups as evenly as possible. Each group has at least $u/(2g)$ indices. For one group $I$ use the notation
\[
 W_I=\sum_{i\in I}\epsilon_{d,i}z_i,\qquad L_I^2=\sum_{i\in I}z_i^2.
\]
Expanding the square and the fourth power gives
\[
 \E W_I^2=L_I^2,\qquad
 \E W_I^4=3 L_I^4-2\sum_{i\in I}z_i^4\le3L_I^4.
\]
On the event $W_I^2<L_I^2/2$ the contribution to the second moment is at most $L_I^2/2$. By Cauchy--Schwarz the remainder satisfies
\[
 \frac{L_I^2}{2}\le
   (\E W_I^4)^{1/2}\Prob\{W_I^2\ge L_I^2/2\}^{1/2}.
\]
It follows by symmetry that
\[
                   \Prob\{W_I\ge L_I/\sqrt2\}\ge1/24.
\]
All these group events are independent conditionally on the chosen index sets and the preceding signs. The contribution from the unused indices is nonnegative with conditional probability at least $1/2$, independently of the groups.

The conditional probability after selecting at least $qs/2$ good indices is at least $24^{-g}/2\ge24^{-p}/2$. Thus the combined event has probability at least $(q/4)24^{-p}$. On it we have
\[
 Z\ge\frac{g\tau}{\sqrt2}\sqrt{\frac{u}{2g}}
       =\tfrac12\tau\sqrt{gu}
       \ge\frac{q a_{d-1}}4\sqrt{p s^d}.
\]
For the last inequality, $u\ge qs/2$ and $p\le s$ imply $g\ge qp/2$.

\smallskip
\noindent\textbf{Case $p>s$.}
Now $q$ may be very small. Count good indices in all of $[N]$ before sampling $S_d$. With probability at least $q/2$ their number is at least $qN/2$. We have $r\le2p/s$. Taking $A_d\ge2A_{d-1}$ gives $N\ge4s/q$. Thus at each of the $s$ draws without replacement, conditional on previous successes, at least $qN/2-s\ge qN/4$ good indices remain. The conditional probability of drawing only good indices is at least $(q/4)^s$.

Given that event the signs can agree with the signs of the $z_i$ on the sample, with probability $2^{-s}$. The sum then satisfies
\[
 Z\ge s\tau=a_{d-1}s\sqrt{r s^{d-1}}
                   \ge a_{d-1}\sqrt{p s^d}.
\]
Multiplying the three probabilities gives
\[
 \frac q2\left(\frac q8\right)^s
       =\exp\bigl(-(s+1)A_{d-1}r-s\log 8-\log 2\bigr).
\]
Its negative logarithm is at most $(4A_{d-1}+\log16)p$, since $sr\le2p$ and $s<p$.

The two cases hold, for example, with
\[
 A_d=4A_{d-1}+\log 96,\qquad
 a_d=\tfrac14 a_{d-1}\exp(-A_{d-1}).
\]
These choices also ensure the size conditions used within the induction.
\end{proof}

\begin{remark}
For $d=1$ the second case is empty. In higher dimensions the first case alone would only give deviations up to $s^{(d+1)/2}$ in \eqref{eq:Z}. The second case raises this to order $s^d$ by passing a smaller deviation parameter to one lower dimension. The product $sr$ determines the cost of this passage.
\end{remark}

\subsection{A common choice for many slices}

For pairwise disjoint vertex sets $U_1,\ldots,U_t$, write
\[
 P_x(U_1,\ldots,U_t)=
     \sum_{u_1\in U_1,\ldots,u_t\in U_t}x_{\{u_1,\ldots,u_t\}} .
\]
This counts every transversal edge once with its weight. We want a large value with a budget on the sum of the part sizes.

\begin{prop}[Box bound]\label{prop:box}
Let $t\le h\le n/2$. Suppose $|x_e|\ge\beta>0$ on every $t$-set. Then there are pairwise disjoint $U_1,\ldots,U_t$ with $\sum_j|U_j|\le h$ such that
\[
                   |P_x(U_1,\ldots,U_t)|\gg_t\beta H(h).
\]
\end{prop}

\begin{proof}
Divide by $\beta$ and assume $\beta=1$. Take $t$ disjoint sets of size $N=\lfloor n/t\rfloor$, leaving any remaining vertices unused. The transversal weights form an array on $[N]^t$. Write $d=t-1$, let $L$ be an integer at least $8t\exp(A_d+2)$ and first suppose $h\ge2L$. Set
\[
 s=\lfloor h/L\rfloor,\qquad
 p=\max\left\{1,\left\lfloor
      \min\left(s^d,\frac{\log(n/h)}{2A_d}\right)
                      \right\rfloor\right\}.
\]
In particular $s\ge h/(2L)$, $1\le p\le s^d$ and
\[
                  p\asymp_t\min\{h^d,\log(n/h)\}.
\]
For the last comparison use $\log(n/h)\ge\log 2$ and $\lfloor u\rfloor\ge u/2$ for $u\ge1$.

There is enough room even for the stronger sampling inequality
\begin{equation}\label{eq:room}
                         N/s\ge4\exp(A_dp).
\end{equation}
In fact $N/s\ge (L/(2t))(n/h)$ and
\[
 \exp(A_dp)\le \max\{\exp(A_d),\sqrt{n/h}\}.
\]
The size of $L$ was chosen to include the case $p=1$ near the middle layer.

Use a \emph{single} choice of the first $d$ samples and their signs for all $N$ last-coordinate slices. By Lemma~\ref{lem:sample} every slice has probability at least $\exp(-A_dp)$ of producing an absolute sum at least $a_d\sqrt{p s^d}$. Hence by \eqref{eq:room} the expected number of good slices is at least $4s$. Fix a choice giving at least $s$ such slices. Take any $s$ of them for the last part and put signs on those indices to make all their contributions positive. The signed sum is at least
\[
                 a_d s\sqrt{p s^d}\gg_t H(h),
\]
since $d+1=t$.

Separate each of the $t$ chosen samples into its positive and negative indices. By expansion the signed sum is a linear combination of at most $2^t$ ordinary box sums with coefficients $+1$ or $-1$. At least one has absolute value at least $2^{-t}$ times the displayed bound. Its total size is at most $ts\le h$.

If $t\le h<2L$, the $t$ singleton parts from any one edge give a box sum of absolute value at least one. As $H(h)\le(2L)^t$, adjusting the constant proves the full assertion.
\end{proof}

\subsection{Two consequences of the sampling range}

Suppose $t=3$ and $h$ is between $\sqrt{\log n}$ and $\log n$, with $h/\sqrt{\log n}\to\infty$ and $h/\log n\to0$. The parameter $p$ above is of order $\log n$ but $s$ is only of order $h$. Thus it is the second case of Lemma~\ref{lem:sample} that supplies the factor $\sqrt{\log n}$ for the two-dimensional slices. Saturating the first case at $p=s$ would lose an unbounded factor.

For contrast, let $h$ grow with $h^{t-1}=o(\log n)$. Then $p=s^{t-1}$ for sufficiently large $n$. The selected box has an absolute sum at least a fixed multiple of $h^t$. In the sign case this forces a definite bias. The constant in the proof may be small, so this argument does not force a box of density arbitrarily close to one. That distinction is relevant when we count jumps inside a fixed density interval.

\section{From a box to exactly the prescribed size}\label{sec:transfer}

The next argument works for unrestricted real edge weights. We will compare the count on one layer of the Boolean lattice to a crossing count on much smaller sets. The two sides of the middle layer call for different averages.

\subsection{Averaging upwards}

For $Z\subseteq[n]$ with $|Z|=u\ge m\ge t$, count pairs $(e,X)$ with $e\subseteq X\subseteq Z$, $|e|=t$ and $|X|=m$. Each edge inside $Z$ occurs in $\binom{u-t}{m-t}$ such sets. Therefore
\begin{equation}\label{eq:average}
 \frac{D_x(Z)}{\binom ut}
    =\frac1{\binom um}\sum_{X\in\binom Zm}
                         \frac{D_x(X)}{\binom mt}.
\end{equation}
Taking absolute values gives
\[
              M_u(x)\le \frac{\binom ut}{\binom mt}M_m(x).
\]
It also proves \eqref{eq:inverse}. Indeed the minority count in $X$ is $(\binom{|X|}t-|D_x(X)|)/2$ for signs. Applying \eqref{eq:average} to an optimizing signing at size $m$ proves feasibility at every larger size. If $m<t$ and $\alpha>0$, some $t$-set necessarily misses a colour, so such an $m$ cannot be feasible.

\subsection{Averaging with specified intersection}

For small sets, averaging upwards gives a bound in the wrong direction. We need an estimate for the unnormalized signed sum on a subset $A$ in terms of $M_m(x)$ with $m\ge |A|$. Write $(z)_i=z(z-1)\cdots(z-i+1)$ for a falling factorial, with $(z)_0=1$.

\begin{lem}[Extrapolation]\label{lem:extrapolate}
Suppose $t\le m\le n/2$. Every set $A$ of size $a\le m$ satisfies
\[
                  |D_x(A)|\le(t+1)(2t)^t M_m(x).
\]
\end{lem}

\begin{proof}
If $a<t$ the sum is zero. Otherwise let
\[
             s_i=\sum_{\substack{e\in\T\\|e\cap A|=i}}x_e,\qquad
             0\le i\le t.
\]
For $0\le j\le a$, take a uniformly random $m$-set meeting $A$ in exactly $j$ vertices. This is possible since $m\le n-a$. The conditional probability that this set contains a particular edge with $i$ vertices in $A$ is
\[
                    \frac{(j)_i(m-j)_{t-i}}
                         {(a)_i(n-a)_{t-i}} .
\]
The mean of the count is consequently given by a polynomial of degree at most $t$,
\[
                Q(z)=\sum_{i=0}^t
                     s_i\frac{(z)_i(m-z)_{t-i}}
                                {(a)_i(n-a)_{t-i}} .
\]
Evaluation at $m$ kills all terms except the last. Thus
\begin{equation}\label{eq:extrap-eval}
                 Q(m)=\frac{\binom mt}{\binom at}D_x(A).
\end{equation}
If $a<m$, evaluation at $m$ is a formal operation on the polynomial. We only use the probability interpretation at integers between zero and $a$.

Choose $z_i=\lfloor ia/t\rfloor$ for $0\le i\le t$. Consecutive nodes differ by at least $\lfloor a/t\rfloor\ge a/(2t)$. The Lagrange formula and $|Q(z_i)|\le M_m(x)$ give
\[
           |Q(m)|\le (t+1)(2tm/a)^t M_m(x).
\]
Since $(a-j)/(m-j)\le a/m$ for $0\le j<t$, we have
\[
                        \frac{\binom at}{\binom mt}\le(a/m)^t.
\]
Using \eqref{eq:extrap-eval} completes the proof.
\end{proof}

\begin{example}[Pairs]
When $t=2$ and $a$ is even, the nodes are $0,a/2,a$. With $v=m/a$ the three coefficients in the evaluation at $m$ are
\[
                (2v-1)(v-1),\qquad -4v(v-1),\qquad v(2v-1).
\]
Their sum is one, while the sum of their absolute values for $v\ge1$ is $8v(v-1)+1$. The prefactor $\binom a2/\binom m2$ is at most $v^{-2}$. Thus the amplification of the sampling errors stays bounded even for $m$ arbitrarily large compared to $a$. Bounding normalized densities in the same reverse direction would lose this cancellation.
\end{example}

\subsection{Two inclusion--exclusion identities}

For pairwise disjoint $U_1,\ldots,U_t$ put $U_I=\bigcup_{i\in I}U_i$ for $I\subseteq[t]$. The following identities recover the same sum from opposite ends of the lattice:
\begin{align}
 P_x(U_1,\ldots,U_t)
     &=\sum_{I\subseteq[t]}(-1)^{t-|I|}D_x(U_I),
                                               \label{eq:boxsmall}\\
     &=\sum_{I\subseteq[t]}(-1)^{|I|}D_x([n]\setminus U_I).
                                               \label{eq:boxlarge}
\end{align}
For \eqref{eq:boxsmall}, an edge outside the union never contributes. If it lies in the union and meets precisely the parts in $J$, it has coefficient $\sum_{I\supseteq J}(-1)^{t-|I|}$, zero unless $J=[t]$. For \eqref{eq:boxlarge} an edge meeting the parts indexed by $J$ has coefficient $\sum_{I\subseteq[t]\setminus J}(-1)^{|I|}$. Again it survives precisely when it meets all $t$ parts, in which case it uses exactly one vertex from each.

\begin{prop}[Quantitative transfer]\label{prop:transfer}
If $\sum_i|U_i|\le h=\min(m,n-m)$ and $t\le m\le n-t$, then
\[
                   |P_x(U_1,\ldots,U_t)|\ll_t M_m(x).
\]
\end{prop}

\begin{proof}
For $m\le n/2$ use \eqref{eq:boxsmall} and Lemma~\ref{lem:extrapolate}. If $m>n/2$, then every complement in \eqref{eq:boxlarge} has at least $m$ vertices, so \eqref{eq:average} gives
\[
 |D_x([n]\setminus U_I)|\le
             \frac{\binom nt}{\binom mt}M_m(x)\ll_t M_m(x).
\]
For the last step one can use $\binom nt\le n^t/t!$ and $\binom mt\ge(m/t)^t$ with $n/m<2$. Summing at most $2^t$ terms finishes the argument.
\end{proof}

\begin{cor}[Lower bound for weights separated from zero]\label{cor:weighted}
If every $|x_e|\ge\beta>0$, then
\[
                M_m(x)\gg_t \beta H(\min(m,n-m))
                       \qquad(t\le m\le n-t).
\]
\end{cor}

\begin{proof}
Apply Proposition~\ref{prop:box} at $h=\min(m,n-m)$ and use Proposition~\ref{prop:transfer} on the resulting box.
\end{proof}

For $\beta=1$ the corollary gives the lower half of Theorem~\ref{thm:profile}. Retaining the absolute lower bound on each entry will allow us to select a single colour in an arbitrary multicolouring. Even the signs of those deviations need not occur with comparable frequencies.

\section{Rounding with bounds on row errors}\label{sec:round}

An upper bound on the middle layers follows from independent rounding. On the largest layers a typical test contains almost every edge. We will use dependence to control the errors on all links, and measure the remaining fluctuations in terms of the number of links used by a test.

\subsection{A distribution with two guarantees}

Let $A=(a_{ij})$ be a real matrix with $r$ rows and $N$ columns, $|a_{ij}|\le1$. Suppose each column has at most $\Delta$ nonzero entries, where $\Delta\ge1$ is an integer. For a fixed $x\in[-1,1]^N$ write
\[
                           L(y)=A(y-x).
\]
We first prove an auxiliary theorem in which the target vector $x$ is arbitrary. This permits restriction to selected columns and rounding to a prescribed proportion later on.

\begin{thm}[Row error distribution]\label{thm:round}
There exists a random $Y\in\{-1,1\}^N$ with $\E Y=x$ such that
\begin{align}
              \|L(Y)\|_\infty&\le 8\Delta \quad\text{almost surely},
                                            \label{eq:hard}\\
 \E\exp\bigl(\langle c,L(Y)\rangle\bigr)
             &\le\exp\bigl(256\Delta^2\|c\|_2^2\bigr)
                         \quad(c\in\R^r).   \label{eq:mgf}
\end{align}
The same distribution works for all $c$.
\end{thm}

For a vector $c$ supported on $b$ coordinates with entries of absolute value at most one, \eqref{eq:hard} implies an absolute bound $8\Delta b$. Equation~\eqref{eq:mgf} gives a fluctuation scale $O(\Delta\sqrt b)$. The smaller scale is useful for a union bound over moderately many vectors. The hard bound remains true even if every possible sign combination is tested.

The dependence on $\Delta$ here is deliberately coarse. In particular, our estimate for the coordinatewise error is of the elementary Beck--Fiala order. The important point will be that $\Delta$ is fixed while $b$ and the number of edges both grow at rates dictated by different parameters.

\subsection{A compact region of fractional vectors}

Write $R=2\Delta$. For a vector $y$ in the cube let
\[
 F=F(y)=\{j:|y_j|<1\},\qquad f=|F| .
\]
We call these coordinates floating. Put $S_i=\{j:a_{ij}\ne0\}$, $f_i=|S_i\cap F|$ and
\[
                    P_i(y)=\sum_{j\in S_i\setminus F}a_{ij}(y_j-x_j).
\]
Call row $i$ large when $f_i>R$ and small otherwise. These designations depend on $y$. In the proof, a large row will retain zero error. When it becomes small we can afford to bound the accumulated error by counting the coordinates that remain to be rounded.

Consider the set $K$ of points in $[-1,1]^N$ satisfying for every $i$
\begin{equation}\label{eq:region}
 \begin{cases}
 L_i(y)=0,                         &f_i>R,\\
 |P_i(y)|\le4R-2f_i,               &f_i\le R.
 \end{cases}
\end{equation}
If $f_i\le R$, the floating terms have total absolute value at most $2f_i$. Hence every point in $K$ satisfies $\|L(y)\|_\infty\le4R$. Also $x\in K$. The use of fixed coordinates only in the second line allows free local variations of the floating coordinates on a face.

\begin{lem}\label{lem:compact}
The set $K$ is compact. At any $y\in K$ with $f>0$, the space
\[
 V=\left\{v\in\R^F:
              \sum_{j\in F}a_{ij}v_j=0\ \text{for every large }i\right\}
\]
has dimension greater than $f/2$. Extending $v$ by zero off $F$, we have $y+\epsilon v\in K$ for all sufficiently small $|\epsilon|$.
\end{lem}

\begin{proof}
To prove closedness, take a sequence in $K$ converging to $y$. Pass to a subsequence on which the floating set and the signs of all fixed coordinates are constant. Every previously fixed coordinate is still fixed with that sign at the limit. Let $g_i$ be the previous number of floating coordinates in row $i$ and let $f_i$ be the number at $y$, so $f_i\le g_i$.

If $g_i>R$, continuity gives $L_i(y)=0$. If this row is now small, its fixed contribution is the negative of its floating contribution, and
\[
                 |P_i(y)|\le2f_i\le4R-2f_i.
\]
If $g_i\le R$, then at most $g_i-f_i$ additional terms enter the fixed sum, each of absolute value at most two. Consequently
\[
             |P_i(y)|\le4R-2g_i+2(g_i-f_i)=4R-2f_i.
\]
All cases give \eqref{eq:region}. Compactness follows from boundedness.

For $f>0$ count incidences to obtain
\[
           \sum_i f_i\le\Delta f,\qquad
           \#\{i:f_i>R\}< f/2.
\]
Thus the defining equations of $V$ leave dimension greater than $f/2$. Along any fixed $v\in V$, small two-sided variations keep the floating set unchanged. The large rows have constant $L_i$ and the small rows have constant $P_i$, so the variations stay in $K$.
\end{proof}

\subsection{A potential for finitely many tests}

For each row set
\begin{equation}\label{eq:energy}
 E_i(y)=
 \begin{cases}
 R, & f_i>R,\\
 \displaystyle\sum_{j\in S_i}(1-y_j^2), & f_i\le R .
 \end{cases}
\end{equation}
The number $E_i$ belongs to $[0,R]$. It is zero at integral points. It is lower semicontinuous throughout the cube. Indeed at a large row the floating coordinates remain floating in a neighbourhood, and at a small row the continuous sum in the second line is at most $R$ at the point in question. Switching to the value $R$ along an approaching sequence cannot lower the limit inferior.

For the rest of this section put $C=16\Delta$ and let
\[
                \mathcal D=\{c\in\R^r:\|c\|_\infty\le1/(2C)\}.
\]
The cutoff makes the derivative of the energy term small compared with the original test coefficients. Larger entries will be handled using \eqref{eq:hard}.

\begin{lem}[Finite tests]\label{lem:finite}
Fix a finite list $\C$ of vectors in $\mathcal D$, nonnegative multipliers $\mu_c$ and $u\in\R^N$. There exists $y\in K\cap\{-1,1\}^N$ with
\begin{equation}\label{eq:finite}
 \langle u,y-x\rangle+
      \sum_{c\in\C}\mu_c\exp\bigl(\langle c,L(y)\rangle\bigr)
      \le\sum_{c\in\C}\mu_c\exp(CR\|c\|_2^2).
\end{equation}
\end{lem}

\begin{proof}
Fix $\delta>0$. Define
\begin{align*}
 \psi_c(y)&=\langle c,L(y)\rangle+
                  C\sum_i c_i^2 E_i(y),\\
 \Phi(y)&=\langle u,y-x\rangle+
     \sum_{c\in\C}\mu_c\exp(\psi_c(y))+\delta\sum_{j=1}^N(1-y_j^2).
\end{align*}
The function $\Phi$ is lower semicontinuous. By Lemma~\ref{lem:compact} it attains a minimum at some $y\in K$. The positive auxiliary term with coefficient $\delta$ will avoid any nondegeneracy condition on the tests.

Suppose $f>0$ at this minimizer. Fix the sets of large and small rows at $y$. We consider derivatives along vectors in $V$ only. The observed sets of floating coordinates are constant under the local variations of Lemma~\ref{lem:compact}. For $j\in F$ put
\[
 b_{cj}=\sum_{\substack{i:\,j\in S_i\\ f_i\le R}}c_i^2,\qquad
 g_{cj}=\sum_{\substack{i:\,j\in S_i\\ f_i\le R}}
                           (c_i a_{ij}-2C c_i^2 y_j).
\]
The derivative of $\psi_c$ in direction $v\in V$ equals $g_c\cdot v$. Indeed the large linear rows have derivative zero on $V$ and the corresponding energies are constant. The second derivative is
\[
                            -2C\sum_{j\in F} b_{cj} v_j^2.
\]
Since $2C|c_i|\le1$ and $|a_{ij}|,|y_j|\le1$, the summands defining $g_{cj}$ have absolute value at most $2|c_i|$. There are at most $\Delta$ of them. Hence
\begin{equation}\label{eq:g}
                             g_{cj}^2\le4\Delta b_{cj}.
\end{equation}

Write $w_c=\mu_c\exp(\psi_c(y))$ and put
\[
                       D_j=\delta/C+\sum_c w_c b_{cj}.
\]
All $D_j$ are strictly positive. The second derivative of $\Phi$ along $v\in V$ is
\begin{equation}\label{eq:second}
          \sum_c w_c (g_c\cdot v)^2
                   -2C\sum_{j\in F}D_j v_j^2.
\end{equation}
The linear term with coefficient $u$ contributes nothing here.

Change variables by $v_j=z_j/\sqrt{D_j}$. In the new coordinates the allowed directions form a subspace $V'$ of dimension $\dim V>f/2$. The first term of \eqref{eq:second}, with the displayed formula for $g_c$, extends to a positive semidefinite form on all $\R^F$. By \eqref{eq:g} its full trace is bounded by
\[
 \sum_{j\in F}D_j^{-1}\sum_c w_c g_{cj}^2
       \le4\Delta\sum_{j\in F}
                \frac{\sum_c w_c b_{cj}}{D_j}
       \le4\Delta f .
\]
The trace on $V'$ is no larger, by extending an orthonormal basis. The second term becomes $-2C\|z\|_2^2$. Its trace on $V'$ is strictly less than $-Cf$. Since $C=16\Delta$, the total trace on $V'$ is negative. At least one permitted direction has strictly negative second derivative. The existence of a two-sided interval in this direction contradicts minimality.

The minimizer is therefore integral. Evaluating $\Phi$ there and at $x$ gives
\[
 \langle u,y-x\rangle+
      \sum_c\mu_c\exp\bigl(\langle c,L(y)\rangle\bigr)
 \le \sum_c\mu_c\exp(CR\|c\|_2^2)+\delta N .
\]
There are finitely many integral points. Taking a sequence $\delta\downarrow0$ and a constant subsequence of minimizers proves \eqref{eq:finite}.
\end{proof}

\subsection{One law for all linear tests}

We include the separation argument because selecting a different signing for each test would not suffice. In the proof of Lemma~\ref{lem:finite}, allowing arbitrary linear terms and arbitrary nonnegative weights has made it possible to place both the first moments and the exponential moments into a single convex problem.

\begin{proof}[Proof of Theorem~\ref{thm:round}]
Let $S=K\cap\{-1,1\}^N$. This is nonempty by Lemma~\ref{lem:finite}. For each $y\in S$ let
\[
              b_c(y)=\exp\bigl(\langle c,L(y)\rangle\bigr)
                                      -\exp(CR\|c\|_2^2).
\]
For a finite family $\C\subseteq\mathcal D$ consider in $\R^N\times\R^{\C}$ the polytope
\[
        P=\mathrm{conv}\left\{(y-x,(b_c(y))_{c\in\C}):y\in S\right\}
\]
and the closed convex cone $Q=\{0\}\times(-\infty,0]^{\C}$.

Suppose $P$ and $Q$ are disjoint. Choose closest points $p_0\in P$, $q_0\in Q$. Such a pair exists by compactness of $P$ and closedness of $Q$, since the distance minimization can be restricted to a large closed ball. Taking the derivative of squared distance along a segment in each set yields, with $w=p_0-q_0$,
\[
         \inf_{p\in P} w\cdot p\ \ge\ w\cdot p_0
          \ >\ w\cdot q_0\ \ge\ \sup_{q\in Q}w\cdot q.
\]
Writing $w=(u,(\mu_c))$, finiteness of the supremum forces all $\mu_c\ge0$ and makes the supremum zero. This contradicts Lemma~\ref{lem:finite}, which gives a point in $P$ with scalar product at most zero.

Hence $P$ meets $Q$. Expressing an intersection point as a convex combination gives a probability law on $S$ with mean $x$ and
\[
         \E\exp\bigl(\langle c,L(Y)\rangle\bigr)
                    \le\exp(CR\|c\|_2^2)\qquad(c\in\C).
\]
The simplex of laws on $S$ is compact. Each of these constraints, as well as the mean constraint, defines a closed subset of it. Since the argument works for every finite family, the finite intersection property gives one law satisfying all inequalities for $c\in\mathcal D$.

For arbitrary $c$ split its coordinates into $c=c'+c''$, where $c'$ agrees with $c$ on $|c_i|\le1/(2C)$ and vanishes elsewhere. The two supports are disjoint. The deterministic estimate gives
\[
 |\langle c'',L(Y)\rangle|
 \le4R\sum_{|c_i|>1/(2C)}|c_i|
 \le8CR\|c''\|_2^2.
\]
Using the moment inequality for $c'$ proves \eqref{eq:mgf} with constant $8CR=256\Delta^2$. Every point of the support belongs to $K$, which proves \eqref{eq:hard}.
\end{proof}

\begin{cor}[Simultaneous tests]\label{cor:union}
Let $c^{(j)}\in\R^r$ be a finite list of vectors, and let $0<\delta_j<1$ with $\sum_j\delta_j<1$. There is a rounding $y$ satisfying \eqref{eq:hard} and, for every $j$,
\[
 |\langle c^{(j)},L(y)\rangle|
 \le\min\left\{8\Delta\|c^{(j)}\|_1,\
         32\Delta\|c^{(j)}\|_2\sqrt{\log(2/\delta_j)}\right\}.
\]
\end{cor}

\begin{proof}
For $c\ne0$ apply \eqref{eq:mgf} to both signs of $\lambda c$ for $\lambda>0$. Markov's inequality gives
\[
 \Prob\{|\langle c,L(Y)\rangle|\ge z\}
 \le2\exp\bigl(256\Delta^2\lambda^2\|c\|_2^2-\lambda z\bigr).
\]
Taking $\lambda=z/(512\Delta^2\|c\|_2^2)$ for $z>0$ gives
\begin{equation}\label{eq:tail-row}
 \Prob\{|\langle c,L(Y)\rangle|\ge z\}
       \le2\exp\left(-\frac{z^2}{1024\Delta^2\|c\|_2^2}\right).
\end{equation}
Substitute the second bound in the minimum and take a union bound. Zero vectors are automatic and the first bound holds throughout the support.
\end{proof}

\begin{remark}[Why keep both bounds?]
Given one size $k$ of the omitted set, the two terms in Corollary~\ref{cor:union} could come from different colourings. The first term is best in a range of small $k$ and the second becomes useful as $k$ increases. Using different colourings at those sizes would leave a gap in the simultaneous assertion of Theorem~\ref{thm:profile}. The compact region \eqref{eq:region} preserves the first estimate throughout minimization of the exponential potential.
\end{remark}

\section{A single colouring at all sizes}\label{sec:upper}

We use the rows from Section~\ref{sec:related} for a slightly more general problem. Let $\mathcal E\subseteq\T$ be an arbitrary set of available edges. Prescribe a target $p_e\in[0,1]$ for each $e\in\mathcal E$. For $A\subseteq[n]$ of size at most $t$ and $z\in\R^{\mathcal E}$ write
\[
  \ell_A(z)=\sum_{\substack{e\in\mathcal E\\ A\subseteq e}}z_e,
  \qquad D_z(X)=\sum_{\substack{e\in\mathcal E\\ e\subseteq X}}z_e.
\]
Equivalently, extend $z$ by zero to the unavailable edges. The row $\ell_\varnothing$ is the total sum. The rows on single vertices are the weighted degrees. The remaining rows are the higher order link sums.

Define the positive scale
\begin{equation}\label{eq:scale}
 G_m=
 \begin{cases}
 H(\min(m,n-m)),& t\le m\le n-t,\\
 1,&\text{otherwise}.
 \end{cases}
\end{equation}
There are no edges in tests with $m<t$, so using a positive bound there is just a convenience.

\begin{thm}[Fractional targets]\label{thm:fractional}
There is a subset $\mathcal R\subseteq\mathcal E$ such that, for $z_e=\one_{\{e\in\mathcal R\}}-p_e$,
\begin{align}
         |\ell_A(z)|&\le 4\cdot2^t\qquad (|A|\le t),\label{eq:links}\\
         |D_z(X)|&\ll_t G_{|X|}\qquad (X\subseteq[n]).\label{eq:sets}
\end{align}
One may also prescribe $|\mathcal R|$ to be either the floor or the ceiling of $\sum_e p_e$, with a change of the constant in \eqref{eq:links}.
\end{thm}

\begin{proof}
The empty edge family is immediate. Otherwise take the matrix with rows $\ell_A$ and columns $e\in\mathcal E$. Its column sparsity is $\Delta=2^t$. Apply Theorem~\ref{thm:round} with $x_e=2p_e-1$ and set $\mathcal R=\{e:Y_e=1\}$. Thus $z_e=(Y_e-x_e)/2$. It follows that the link errors satisfy \eqref{eq:links}. We choose an outcome that also controls all induced counts.

For a test $X$ with $|X|=m\ge t$ there are two formulas. Directly,
\begin{equation}\label{eq:direct}
              D_z(X)=\sum_{A\in\binom Xt}\ell_A(z).
\end{equation}
A missing edge has zero row here. Alternatively, for $W=[n]\setminus X$ of size $k$ we have
\begin{equation}\label{eq:complement}
         D_z(X)=\sum_{\substack{A\subseteq W\\|A|\le t}}
                                      (-1)^{|A|}\ell_A(z).
\end{equation}
Indeed the coefficient of $z_e$ in \eqref{eq:complement} is $\sum_{A\subseteq e\cap W}(-1)^{|A|}$, which is one if $e$ avoids $W$ and zero otherwise.

Use \eqref{eq:direct} when $m\le n/2$ and \eqref{eq:complement} otherwise. For $h=\min(m,n-m)\ge t$, either expression uses a coefficient vector $c_X$ with entries in $\{0,1,-1\}$, with
\begin{equation}\label{eq:testlength}
              \|c_X\|_1=\|c_X\|_2^2\le(t+1)h^t .
\end{equation}
If $m>n/2$ and $n-m<t$, at most $2^{t-1}$ terms in \eqref{eq:complement} suffice. For $m\ge t$ the case $n-m<t$ always has $m>n/2$. Thus all these exceptional sizes are covered deterministically by \eqref{eq:links}.

For each test in the range $h\ge t$ assign
\[
                    \delta_X=\frac{1}{2(n+1)\binom nm}.
\]
Over all tests these numbers sum to at most $1/2$. Since $\binom nm=\binom nh\le(\ee n/h)^h$,
\begin{equation}\label{eq:budget}
          \log(2/\delta_X)
              \le\log(4(n+1))+h\log(\ee n/h)
              \ll h\log(n/h).
\end{equation}
For the last estimate, $\log(n/h)\ge\log2$ and $\log n=\log h+\log(n/h)\le h+\log(n/h)$. The constant is absolute.

Corollary~\ref{cor:union}, with $\ell_A(z)=L_A(Y)/2$, now gives an outcome with all these bounds:
\[
 |D_z(X)|\ll_t \min\{h^t,\ h^{t/2}\sqrt{h\log(n/h)}\}.
\]
Together with the deterministic estimates this proves \eqref{eq:sets}.

For the assertion on the total size, the empty row in \eqref{eq:links} shows that at most $4\cdot2^t+1$ edges need to be changed. There are enough edges of the required status since the desired total lies in $[0,|\mathcal E|]$. Each change affects every row and every induced count by at most one. Since $G_m$ is bounded below by an absolute positive constant throughout, the change is absorbed in the indicated constants.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:profile}]
Apply Theorem~\ref{thm:fractional} on all edges with $p_e=1/2$ and multiply the errors by two. This gives one signing for all sizes. Corollary~\ref{cor:weighted} gives the lower bound.
\end{proof}

\subsection{Bias and hereditary estimates}

For $0<p<1$ consider the least possible value of
\[
       \max_{X\in\binom{[n]}m}
            \left|e_{\mathcal R}(X)-p\binom mt\right|
\]
over all simple $t$-graphs $\mathcal R$, where $e_{\mathcal R}(X)=|\binom Xt\cap\mathcal R|$. Denote this minimum by $B_m(p)$. The target $p$ need not be the actual edge density. The previous argument allows the additional requirement that the total count be $\lfloor p\binom nt\rfloor$ or $\lceil p\binom nt\rceil$.

\begin{cor}\label{cor:bias}
If $h=\min(m,n-m)\ge t$, then
\[
           \min(p,1-p)H(h)\ll_t B_m(p)\ll_t H(h).
\]
The same estimates hold with either total count requirement, and the upper bounds for a fixed requirement are simultaneous in $m$.
\end{cor}

\begin{proof}
Apply Corollary~\ref{cor:weighted} to $x_e=\one_{\{e\in\mathcal R\}}-p$. For the upper bound use Theorem~\ref{thm:fractional}.
\end{proof}

In particular the answer is of order $H(h)$ for any fixed $p$ strictly between zero and one, even if one chooses $p$ to be a realizable global edge density and imposes it exactly. The dependence on a vanishing $p$ in this corollary leaves room between the estimates. The advantage of the upper bound is its uniformity over all target arrays.

In matrix terminology, the simultaneous result also controls linear discrepancy after deleting arbitrary columns. To see this, let
\[
 W_{X,e}=\frac{\one_{\{e\subseteq X\}}}{G_{|X|}},
              \qquad X\subseteq[n],\quad e\in\T .
\]
For any $\mathcal E\subseteq\T$ and any $p\in[0,1]^{\mathcal E}$ there is a vector $b\in\{0,1\}^{\mathcal E}$ such that
\begin{equation}\label{eq:hereditary}
                        \|W_{\mathcal E}(b-p)\|_\infty\ll_t1 ,
\end{equation}
where $W_{\mathcal E}$ restricts to the columns in $\mathcal E$. For the full family and $p_e=1/2$ the maximum over even one layer with $t\le m\le n-t$ is bounded below by a positive constant depending only on $t$. Thus the normalization has the correct order separately on every such layer. This hereditary formulation also explains why the same proof can be used repeatedly after some colours have been assigned.

\subsection{Comparison with a Gaussian argument}

For clarity we give a second, shorter route to the upper estimate at a \emph{single} size in the signing problem. It places the role of the simultaneous assertion in perspective. This paragraph uses Banaszczyk's theorem \cite{Bana} as an external result and is independent of our proof of Theorem~\ref{thm:profile}.

Let $g$ be a vector of independent standard Gaussians in the space indexed by all link rows. At a fixed size $m$ in the main range the vectors $c_X$ of \eqref{eq:testlength} satisfy
\[
  \Prob\{|\langle c_X,g\rangle|>
             \|c_X\|_2\sqrt{2\log(8\binom nm)}\}
      \le\frac{1}{4\binom nm}.
\]
This follows from the Gaussian moment generating function and Markov's inequality. The intersection of the corresponding closed slabs has Gaussian mass at least $3/4$. Intersect also with a sufficiently large centred ball, losing at most $1/4$ of the mass. The resulting convex body has mass at least $1/2$. Every column of the link matrix has norm $2^{t/2}$. By scaling the columns and applying the vector balancing theorem, there is a signing whose link vector lies in a dilation of this body by a constant depending only on $t$. This yields the square-root term of \eqref{eq:H}.

The other term follows by taking a signing with bounded link discrepancies and summing their absolute values. For a single prescribed size one can use whichever construction gives the smaller bound. Our proof of Theorem~\ref{thm:fractional} arranges the two controls for the same rounding, includes fractional targets, and gives \eqref{eq:hereditary} without appealing to a Gaussian balancing result.

\section{A local comparison between layers}\label{sec:local}

The global profile permits variations by constant factors. To count the number of distinct values we need greater resolution at the scale of one vertex. We obtain it before minimizing over colourings.

\subsection{An extrapolation of one step}

For $t\le m<n$ put $h=\min(m,n-m)$. Fix an $m$-set $X$. For $0\le j\le n-m$ let $P(j)$ be the average of $D_x(X\cup J)$ over the $j$-sets $J$ disjoint from $X$. For $n-m\ge t$ this is a polynomial in $j$ of degree at most $t$, given explicitly by
\begin{equation}\label{eq:extension}
     P(z)=\sum_{i=0}^t
       \frac{(z)_i}{(n-m)_i}
          \sum_{\substack{e\in\T\\ |e\setminus X|=i}}x_e .
\end{equation}
In particular $P(0)=D_x(X)$. The earlier extrapolation of Lemma~\ref{lem:extrapolate} moved a possibly long distance. Here we move by one and exploit the extra precision this provides.

\begin{lem}\label{lem:step}
For $h\ge4t$ there are nodes $z_0,\ldots,z_t$ in $[1,h]\cap\mathbb Z$, with $z_0=1$, and real coefficients $\gamma_0,\ldots,\gamma_t$ depending only on $h,t$ such that every polynomial of degree at most $t$ satisfies
\begin{align}
             P(0)&=\sum_{i=0}^t\gamma_i P(z_i),\label{eq:onepoly}\\
          1\le\gamma_0&\le1+C_t/h,\qquad
                       \sum_{i=1}^t|\gamma_i|\le C_t/h.
                                                   \label{eq:coeff}
\end{align}
\end{lem}

\begin{proof}
For $1\le i\le t$ take $z_i=\lfloor ih/t\rfloor$. All distinct nodes are separated by at least $h/(2t)$, including the separation from $1$. The Lagrange coefficient at $1$ is
\[
 \gamma_0=\prod_{i=1}^t\frac{z_i}{z_i-1}
       \le(1+2t/h)^t=1+O_t(1/h).
\]
It is positive and at least one. For each other coefficient the numerator contains $z_0=1$, so its absolute value is at most $h^{t-1}/(h/(2t))^t$. Summing proves the claim.
\end{proof}

The normalization by $\binom mt$ preserves these estimates. More precisely, for $h\ge4t$,
\begin{equation}\label{eq:normstep}
 \frac{\binom{m+1}t}{\binom mt}
      =1+\frac{t}{m+1-t}=1+O_t(1/h),\qquad
 \frac{\binom{m+h}t}{\binom mt}\ll_t1 .
\end{equation}
For the second bound use $h\le m$ and the product formula for the binomial ratio.

\begin{prop}[Adjacent sizes]\label{prop:adj}
For every real edge array and $h\ge4t$,
\begin{equation}\label{eq:pointstep}
 \frac{M_{m+1}(x)}{\binom{m+1}t}
 \le\frac{M_m(x)}{\binom mt}
 \le(1+C_t/h)\frac{M_{m+1}(x)}{\binom{m+1}t}.
\end{equation}
In particular $d_{m+1}\le d_m\le(1+C_t/h)d_{m+1}$.
\end{prop}

\begin{proof}
The first inequality is \eqref{eq:average}. Put $d=M_{m+1}(x)/\binom{m+1}t$. For every $1\le j\le h$ and every $j$-set $J$ disjoint from $X$, formula \eqref{eq:average} at size $m+1$ gives
\[
                   |D_x(X\cup J)|\le d\binom{m+j}t.
\]
The triangle inequality gives the same bound on $|P(j)|$. Lemma~\ref{lem:step} and \eqref{eq:normstep} give
\begin{align*}
 \frac{|D_x(X)|}{\binom mt}
 &\le d\left(
      \gamma_0\frac{\binom{m+1}t}{\binom mt}
         +\sum_{i=1}^t|\gamma_i|\frac{\binom{m+h}t}{\binom mt}\right)\\
 &\le d(1+C_t/h)
\end{align*}
after increasing $C_t$. Take the maximum over $X$. Minimizing the two pointwise inequalities proves the assertion for $d_m$.
\end{proof}

\subsection{Asymmetric error constraints}

We record a pointwise form that will be used for several colours. For an array $x$ suppose that at size $m+1$ the normalized counts satisfy
\begin{equation}\label{eq:one-sided}
             -D\le \frac{D_x(Z)}{\binom{m+1}t}\le bD,
                    \qquad |Z|=m+1 ,
\end{equation}
for $D\ge0$ and $b\ge1$. Then at size $m$, for $h\ge4t$,
\begin{equation}\label{eq:onesidedstep}
               \frac{D_x(X)}{\binom mt}
                     \ge -(1+C_{t,b}/h)D .
\end{equation}
Indeed the inequalities \eqref{eq:one-sided} propagate to every larger size by averaging. In \eqref{eq:onepoly} the coefficient $\gamma_0$ is positive, so only the lower bound $-D$ enters its contribution. For every other node use the absolute bound $bD$. The sum of these latter contributions after normalization has magnitude $O_t(bD/h)$ by \eqref{eq:coeff} and \eqref{eq:normstep}. This explains why a constant asymmetry factor need not multiply the main term in the one-step inequality.

\subsection{A counting principle}

The jump locations in the open interval are exactly the distinct $q_m$ in that interval. To verify this, fix a distinct interior value $q$ and let $m_0,m_1$ be the first and last indices with $q_m=q$. Immediately below $q$ and at $q$ the threshold is $m_0$. Immediately above $q$ it is $m_1+1$, including the possibility $m_1=n$. Away from the finitely many values the feasible indices are locally constant. For the strict convention, feasibility at $m$ is $\alpha<q_m$, so the same conclusion holds with the value at a jump taken on the other side.

\begin{lem}[Counting strict changes]\label{lem:product}
Let $L<U$ and $H_0=\min(L,n-U)\ge4t$. If
\[
               0<d_U\le d_L/2,\qquad d_L<1,
\]
then at least $c_t H_0$ distinct elements of $\J_n$ occur among $q_L,\ldots,q_{U-1}$.
\end{lem}

\begin{proof}
For $L\le j<U$ the values $d_j$ are positive and the ratio $d_j/d_{j+1}$ lies between one and $1+C_t/H_0$. Hence
\[
 \log 2\le\log\frac{d_L}{d_U}
       =\sum_{j=L}^{U-1}\log\frac{d_j}{d_{j+1}}
       \le\frac{C_t}{H_0}\#\{j\in[L,U):d_j>d_{j+1}\}.
\]
Every strict drop gives a distinct $q_j$, and $0<q_j<1/2$ throughout this range.
\end{proof}

We will also use the absolute bound
\begin{equation}\label{eq:individual}
 0\le q_{m+1}-q_m
        \le \frac{C_t d_{m+1}}{2h}
        \le \frac{C_t}{2h},\qquad h\ge4t.
\end{equation}
Here $d_{m+1}\le1$ by the triangle inequality.

\section{How the jumps are distributed}\label{sec:scales}

Write
\[
 \theta=\frac{t-1}{2},\quad \nu=\frac{t+1}{2},\quad
 \rho(u)=u^{-\theta}\sqrt{\log(n/u)},\quad
 L_n=(\log n)^{1/(t-1)}.
\]
For $t\le u\le n/2$ integral, Theorem~\ref{thm:profile} gives
\begin{align}
 d_u&\asymp_t\min\{1,\rho(u)\},                \label{eq:smallprofile}\\
 d_{n-u}&\asymp_t n^{-t}H(u).                 \label{eq:largeprofile}
\end{align}
The normalization is different in these two equations. It accounts for the very different distances to $1/2$ that can occur for complementary indices.

\begin{thm}[Jumps on two ranges of indices]\label{thm:ranges}
There exist $\eta\in(0,1/2)$ and $C>0$ depending only on $t$ such that the following assertions hold for all sufficiently large $n$.
\begin{enumerate}
\item For every $C L_n\le M\le n/2$, the indices
\[
                    \lfloor\eta M\rfloor\le m<M
\]
contribute $\asymp_t M$ distinct elements of $\J_n$. Their distances below $1/2$ are $\asymp_t\rho(M)$.
\item For every $C\le K\le n/2$, the indices
\[
                     n-K\le m<n-\lfloor\eta K\rfloor
\]
contribute $\asymp_t K$ distinct elements of $\J_n$. Their distances below $1/2$ are $\asymp_t H(K)/n^t$.
\end{enumerate}
In each case a jump is counted if its value is $q_m$ for an index in the stated range.
\end{thm}

\begin{proof}
Choose constants $c_1,C_1$ which work in both directions of \eqref{eq:smallprofile} and \eqref{eq:largeprofile}, with $0<c_1<1<C_1$. We first describe the restrictions needed on $\eta$ and subsequently take $C$ large enough.

For $L=\lfloor\eta M\rfloor$ with $\eta M\ge2$, we have
\begin{equation}\label{eq:ratio-small}
 \eta^{-\theta}\le\frac{\rho(L)}{\rho(M)}
       \le(2/\eta)^\theta
                      \sqrt{1+\log(2/\eta)/\log2}.
\end{equation}
The left inequality follows from $L\le\eta M$ and the monotonicity of the logarithm in this expression. The right follows from $L\ge\eta M/2$ and $M\le n/2$. Choose $\eta$ small enough that $c_1\eta^{-\theta}\ge2C_1$. For $M\ge C L_n$ we have
\[
                      \rho(M)\le C^{-\theta}.
\]
After $\eta$ is fixed, \eqref{eq:ratio-small} lets us choose $C$ large enough that $C_1\rho(L)<1$. Consequently
\[
                 0<2d_M\le d_L<1.
\]
Lemma~\ref{lem:product} gives $\gg_t L\gg_t M$ distinct jumps. There are at most $M$ indices. For every intermediate index $m$, equations \eqref{eq:smallprofile} and \eqref{eq:ratio-small} give $1/2-q_m=d_m/2\asymp_t\rho(M)$.

For the second range write $b=\lfloor\eta K\rfloor$ and assume $\eta K\ge2$. The two terms defining $H$ satisfy
\[
 \frac{b^t}{K^t}\le\eta^t,\qquad
 \frac{b^\nu\sqrt{\log(n/b)}}{K^\nu\sqrt{\log(n/K)}}
             \le\eta^\nu\sqrt{1+\log(2/\eta)/\log2}.
\]
Both ratios are at least $(\eta/2)^t$. Taking the minimum in the numerator and denominator preserves the common lower and upper bounds, so
\begin{equation}\label{eq:ratio-big}
 (\eta/2)^t\le\frac{H(b)}{H(K)}
     \le\eta^\nu\sqrt{1+\log(2/\eta)/\log2}.
\end{equation}
Require in addition that $C_1$ times the upper bound in \eqref{eq:ratio-big} be at most $c_1/2$. This is possible simultaneously with the first restriction on $\eta$. Enlarge $C$ so that $b\ge4t$ whenever $K\ge C$. From \eqref{eq:largeprofile},
\[
             0<2d_{n-b}\le d_{n-K}.
\]
Also $d_{n-K}\le d_{\lfloor n/2\rfloor}=O_t(n^{-\theta})<1$ for large $n$. Lemma~\ref{lem:product} now applies to $L=n-K$ and $U=n-b$. Since $\min(L,n-U)=b$, this gives the lower bound on the count. The upper bound is immediate. The endpoint estimates in \eqref{eq:largeprofile} and \eqref{eq:ratio-big}, together with monotonicity of $d_m$, give the distance assertion.
\end{proof}

\begin{cor}\label{cor:middle}
There are $\asymp_t n$ distinct jumps. For suitable $0<c_t<C_t$ there are already $\asymp_t n$ of them in
\[
       [\,1/2-C_t n^{-\theta},\ 1/2-c_t n^{-\theta}\,].
\]
\end{cor}

\begin{proof}
Take $M=\lfloor n/2\rfloor$ in Theorem~\ref{thm:ranges} and use the trivial bound of $n$ on the number of indices.
\end{proof}

\subsection{Intervals away from balance}

The second part of Theorem~\ref{thm:jumps} requires information about how early a prescribed positive density can be achieved. We isolate the external input. By Mubayi \cite[Corollary~3]{Mubayi}, for each fixed $\gamma\in(0,1/2)$ the least size $s$ guaranteeing the existence of a colouring with both colour densities \emph{strictly} greater than $\gamma$ on every set of size at least $s$ is
\begin{equation}\label{eq:mubayi}
                         \asymp_{t,\gamma} L_n .
\end{equation}
We use this only for the lower bound on $s$. For the upper bound \eqref{eq:smallprofile} suffices. In fact for every fixed $b<1/2$ and sufficiently large $C=C(t,b)$, at $U=\lceil C L_n\rceil$ we have $d_U<1-2b$.

\begin{proof}[Proof of Theorem~\ref{thm:jumps}]
Corollary~\ref{cor:middle} proves the total count. Fix $0<a<b<1/2$. Apply \eqref{eq:mubayi} with $\gamma=a/2$. There is a constant $c=c(t,a)>0$ such that $L=\lfloor c L_n\rfloor$ is strictly below that threshold for all large $n$. If $q_L\ge a$, both colours would have density greater than $\gamma$ at size $L$ and above, a contradiction. Thus $q_L<a$. Choose $U=\lceil C L_n\rceil$ with $q_U>b$ as above and with $C>c$.

All jumps in $(a,b)$ occur between $L$ and $U$, so their number is $O_{t,a,b}(L_n)$. For a lower bound consider the successive distinct values of $q_j$ for $L\le j\le U$. Each consecutive difference is at most $C_t/(2L)$ by \eqref{eq:individual}, since $U\le n/2$ for large $n$. If $r$ values lie strictly inside $(a,b)$ then the length $b-a$ is covered by at most $r+1$ such gaps, including truncated end gaps. Hence
\[
                      r+1\ge \frac{2(b-a)L}{C_t}.
\]
This proves the matching lower bound for the open interval.
\end{proof}

A uniform variant follows immediately. For fixed $0<a_0<b_0<1/2$ there is $c>0$, depending on $t,a_0,b_0$, such that every open subinterval $(a,b)$ of $(a_0,b_0)$ contains at least
\[
                             c(b-a)L_n-1
\]
distinct jumps for all large $n$. Indeed one pair of indices $L,U$ chosen at the exterior endpoints works for every such subinterval. This also gives a bound on the largest gap in the interior of the density range.

\section{Inverting the profile near balance}\label{sec:inverse}

The exact-size estimates also determine how rapidly the threshold approaches $n$ as the required density increases. Here both $n$ and the density vary. Write
\[
 \alpha=(1-\epsilon)/2,\qquad
 U=\epsilon n^\theta,\qquad V=\epsilon n^t=U n^\nu ,
\]
with $\theta=(t-1)/2$ and $\nu=(t+1)/2$ as before. By \eqref{eq:inverse}, for $0<\epsilon<1$ the first feasible layer is the least $m\ge t$ with $d_m\le\epsilon$, with value $n+1$ if no such layer exists.

\begin{thm}[Moving density]\label{thm:moving}
Suppose $\epsilon=\epsilon(n)>0$ tends to zero, and write $F=F(n,(1-\epsilon)/2)$.
\begin{enumerate}
\item If $U\to\infty$, then
\[
                F\asymp_t
        \left(\frac{\log U}{\epsilon^2}\right)^{1/(t-1)} .
\]
\item If $0<a\le U\le b<\infty$ for fixed constants $a,b$, then both $F$ and $n-F$ are $\asymp_{t,a,b} n$.
\item If $U\to0$ and $V\to\infty$, then
\[
       n-F\asymp_t\max\left\{V^{1/t},
         \left(\frac{V^2}{\log(1/U)}\right)^{1/(t+1)}
                         \right\}.
\]
\item If $V=O(1)$, then $F=n+O(1)$ with the constant depending on $t$ and the bound on $V$.
\end{enumerate}
\end{thm}

\begin{proof}
Throughout, compare \eqref{eq:smallprofile} and \eqref{eq:largeprofile} with $\epsilon$. It is sufficient to find one size for which $d_m>\epsilon$ and one for which $d_m\le\epsilon$, since $d_m$ is nonincreasing.

For the first assertion put
\[
  x=\left(\frac{\log U}{\epsilon^2}\right)^{1/(t-1)}
             =n\left(\frac{\sqrt{\log U}}{U}\right)^{1/\theta}.
\]
Then $x\to\infty$ and $x=o(n)$. For every fixed $c>0$,
\[
 \log\frac{n}{cx}
     =\frac1\theta\left(\log U-\frac12\log\log U\right)-\log c.
\]
It follows that
\[
 \frac{\rho(\lfloor cx\rfloor)}{\epsilon}
       \longrightarrow c^{-\theta}/\sqrt\theta .
\]
In particular $\rho(\lfloor cx\rfloor)\to0$ for each such $c$. Taking first a small and then a large fixed $c$ in \eqref{eq:smallprofile} proves the first assertion.

For the second assertion let $\delta\in(0,1/2)$ be a small fixed constant and $j=\lfloor\delta n\rfloor$. From \eqref{eq:smallprofile} and \eqref{eq:largeprofile},
\begin{align*}
           n^\theta d_j&\asymp_t\delta^{-\theta}\sqrt{\log(1/\delta)},\\
           n^\theta d_{n-j}&\asymp_t\delta^\nu\sqrt{\log(1/\delta)}
\end{align*}
for all large $n$, with the starting value of $n$ allowed to depend on $\delta$. The first expression grows and the second tends to zero as $\delta$ tends to zero. Choose $\delta$ so the first exceeds $b$ and the second is below $a$. Thus $j<F\le n-j$.

For the third assertion we seek the largest omitted size $k$ that is feasible. Define
\[
   x=V^{1/t},\qquad
   y=\left(\frac{V}{\sqrt{\log(1/U)}}\right)^{1/\nu},
   \qquad z=\max(x,y).
\]
Then $z\to\infty$, $z=o(n)$, and, writing $W=\log(1/U)$,
\[
 \frac yn=\left(\frac{U}{\sqrt W}\right)^{1/\nu},\qquad
 \log(n/y)=\frac{W+\tfrac12\log W}{\nu}.
\]
The second expression gives
\begin{equation}\label{eq:yinverse}
      \frac{(cy)^\nu\sqrt{\log(n/(cy))}}{V}
                         \longrightarrow\frac{c^\nu}{\sqrt\nu}
\end{equation}
for any fixed $c>0$, whether or not $y$ itself tends to infinity. Also $(cx)^t=c^tV$. Both terms in $H(k)$ are increasing for $0<k\le n/2$. For the logarithmic term its derivative has the sign of $\nu-1/(2\log(n/k))$, which is positive there.

At $k=\lfloor cz\rfloor$ with $c$ small and fixed, use the power term if $z=x$ and \eqref{eq:yinverse} if $z=y$. This makes $H(k)/V$ as small as desired for all large $n$. In contrast at $k=\lceil Cz\rceil$ with $C$ large and fixed both terms are large compared with $V$, by monotonicity and the estimates at $Cx$ and $Cy$. Equation~\eqref{eq:largeprofile} yields a feasible and an infeasible omitted size, respectively. This proves the claimed order of $n-F$. The maximum of the two inverse scales arises because $H$ is their forward minimum.

Finally, for each fixed integer $k\ge t$, $H(k)=k^t$ once $n$ is sufficiently large. If $V$ stays bounded, take that fixed $k$ large enough that $n^td_{n-k}>V$ by \eqref{eq:largeprofile}. Then $n-k<F\le n+1$.
\end{proof}

\subsection{Power-law examples}

Consider $\epsilon=n^{-\gamma}$ for fixed $\gamma>0$. When $0<\gamma<\theta$ we obtain
\[
          F\asymp_{t,\gamma}
                   n^{2\gamma/(t-1)}(\log n)^{1/(t-1)} .
\]
At $\gamma=\theta$ the threshold stays a positive fraction of $n$ away from both endpoints. For $\theta<\gamma<t$, the logarithmic inverse term in part~3 dominates, so
\[
            n-F\asymp_{t,\gamma}
              n^{2(t-\gamma)/(t+1)}(\log n)^{-1/(t+1)} .
\]
For $t=3$ the dividing exponent is $\theta=1$. For example $\epsilon=n^{-1/2}$ gives $F\asymp \sqrt{n\log n}$, whereas $\epsilon=n^{-2}$ gives $n-F\asymp\sqrt n/(\log n)^{1/4}$.

The power term in the maximum in part~3 is visible at a finer scale. Let $V=(\log n)^b$ with $b>0$ fixed. Then $\log(1/U)\sim\nu\log n$ and
\[
 n-F\asymp_{t,b}
     (\log n)^{\max\{b/t,\,(2b-1)/(t+1)\}} .
\]
The two exponents coincide at $b=t/(t-1)$. This change occurs while the number of omitted vertices is still growing. Thus it is distinct from the parity effects at bounded omitted sizes.

\section{A fixed number of colours}\label{sec:multi}

For $r\ge2$ fixed we allow $r$ colours on the $t$-sets. Two distinctions arise. A colouring should approximate $r$ target counts simultaneously. Also the threshold condition concerns only deficits, since an excess of one colour is allowed until it forces another colour to fall below the target.

\subsection{Prescribed proportions}

Let $\pi_1,\ldots,\pi_r>0$ sum to one. Denote by $e_i(X)$ the number of $t$-sets in $X$ receiving colour $i$.

\begin{prop}[Simultaneous colour counts]\label{prop:multicolor}
There is a colouring such that for every $i$ and every $X\subseteq[n]$,
\[
               \left|e_i(X)-\pi_i\binom{|X|}t\right|
                           \ll_{t,r} G_{|X|}.
\]
For every $i$ and $A$ of size at most $t$, the number of edges of colour $i$ containing $A$ differs from $\pi_i\binom{n-|A|}{t-|A|}$ by $O_{t,r}(1)$.
\end{prop}

\begin{proof}
Use successive fractional splits, a version of the method of \cite{DS}. At stage $i$ let $\mathcal E_i$ be the remaining edges and put $s_i=\sum_{j=i}^r\pi_j$. Start with $\mathcal E_1=\T$. If $i<r$, apply Theorem~\ref{thm:fractional} to the available edges with targets $\pi_i/s_i$ and give the chosen edges colour $i$.

Write $a_i(X)$ for the number of edges of $\mathcal E_i$ inside $X$. Define the residual and split errors by
\[
 R_i(X)=a_i(X)-s_i\binom{|X|}t,\qquad
 E_i(X)=e_i(X)-\frac{\pi_i}{s_i}a_i(X).
\]
The theorem gives $|E_i(X)|\ll_t G_{|X|}$ on all sets at once. Direct subtraction gives
\begin{align*}
 e_i(X)-\pi_i\binom{|X|}t
       &= E_i(X)+\frac{\pi_i}{s_i}R_i(X),\\
 R_{i+1}(X)&=\left(1-\frac{\pi_i}{s_i}\right)R_i(X)-E_i(X).
\end{align*}
Since $R_1(X)=0$ and all ratios are in $[0,1]$, these equations bound every error by the sum of at most $r-1$ split errors in absolute value. Give the remaining edges the last colour. The same two identities apply to counts of edges containing a given $A$, where \eqref{eq:links} gives an absolute bound for each split error.
\end{proof}

For equal proportions let
\[
 D^{(r)}_m=\min_{\text{colourings}}\;
             \max_{\substack{|X|=m\\ 1\le i\le r}}
             \left(\frac1r-\frac{e_i(X)}{\binom mt}\right),
 \qquad q^{(r)}_m=\frac1r-D^{(r)}_m ,
\]
for $m\ge t$. The maximum includes a nonnegative value on each $X$ since the $r$ deviations sum to zero. For $r=2$ one has $D^{(2)}_m=d_m/2$. Define $F_r(n,\alpha)$ as before, now requiring every colour to have density at least $\alpha$, and take $\alpha\in(0,1/r)$.

\begin{thm}[Deficits and jumps in several colours]\label{thm:multijumps}
For $h=\min(m,n-m)\ge t$,
\[
                 D^{(r)}_m\asymp_{t,r}\frac{H(h)}{\binom mt}.
\]
For $m\ge t$ and $n-m<t$ the numerator $\binom mt D^{(r)}_m$ is $O_{t,r}(1)$. The upper bounds hold for a common colouring. For $h\ge4t$,
\begin{equation}\label{eq:multi-adj}
     D^{(r)}_{m+1}\le D^{(r)}_m
                \le(1+C_{t,r}/h)D^{(r)}_{m+1}.
\end{equation}
There are $\asymp_{t,r} n$ distinct discontinuities of $F_r(n,\cdot)$ in $(0,1/r)$, and $\asymp_{t,r,a,b} L_n$ in every fixed subinterval $(a,b)$ with $0<a<b<1/r$.
\end{thm}

\begin{proof}
Use Proposition~\ref{prop:multicolor} with $\pi_i=1/r$ for the upper estimates. For an arbitrary colouring fix a colour, say the first, and use
\[
                        x_e=\one_{\{e\text{ has colour }1\}}-1/r.
\]
Every $|x_e|\ge1/r$, so there is an $m$-set with absolute count deviation $\gg_t H(h)/r$ by Corollary~\ref{cor:weighted}. If this is an excess, some other colour has a deficit of at least the excess divided by $r-1$. This proves the lower estimate.

The first inequality of \eqref{eq:multi-adj} follows by averaging each colour. Take a colouring attaining $D=D^{(r)}_{m+1}$. For any selected colour the normalized error on each $(m+1)$-set lies between $-D$ and $(r-1)D$. Indeed the other $r-1$ deviations are each at least $-D$ and all $r$ sum to zero. Apply \eqref{eq:onesidedstep} with $b=r-1$ to every colour. This proves the second inequality of \eqref{eq:multi-adj} with the same colouring.

For the jump count, the feasibility criterion is now $\alpha\le q^{(r)}_m$ for $m\ge t$. The normalized discrepancies $rD^{(r)}_m$ lie in $[0,1]$. They satisfy \eqref{eq:smallprofile} and \eqref{eq:largeprofile} with constants depending also on $r$, as well as the ratio estimate \eqref{eq:multi-adj}. The proof of Lemma~\ref{lem:product} applies verbatim to these nonincreasing quantities because strict drops correspond to strict rises of $q^{(r)}_m$. For $M=\lfloor n/2\rfloor$, choose a sufficiently small fixed $\eta$ in \eqref{eq:ratio-small} to obtain
\[
   0<2rD^{(r)}_M\le rD^{(r)}_{\lfloor\eta M\rfloor}<1
\]
for all large $n$. This gives $\gg_{t,r} n$ jumps, and there are at most $n$.

To treat a fixed interior interval, retain the first colour and merge the rest into a second colour. If every colour had density at least $a$, both merged colours would have density strictly greater than $a/2$. Thus \eqref{eq:mubayi} again gives $q^{(r)}_L<a$ for $L=\lfloor cL_n\rfloor$ with $c>0$ small. At $U=\lceil C L_n\rceil$ the upper estimate on $D^{(r)}_U$ gives $q^{(r)}_U>b$ for sufficiently large $C$. On $[L,U]$ each step in $q^{(r)}_j$ has size $O_{t,r}(1/L)$ by \eqref{eq:multi-adj}. The gap count in the proof of Theorem~\ref{thm:jumps} now gives the result.
\end{proof}

The normalization $rD^{(r)}_m$ also gives the moving-density estimates of Theorem~\ref{thm:moving} for $F_r(n,(1-\epsilon)/r)$, with constants depending additionally on $r$. Indeed the proof used only monotonicity, the two profile estimates and the bounded error for a bounded number of omitted vertices. In particular no new almost monochromatic set theorem is required for this extension.

\section{The last layers and exact balance}\label{sec:last}

We return to two colours. Near the upper endpoint of the density range, integer restrictions influence the profile even for very large $n$. We give exact results for the last two layers and describe the general zero-error condition.

\subsection{A link criterion}

Let $x$ be a signing of all edges and keep the notation $\ell_A(x)=\sum_{e\supseteq A}x_e$. For $0\le k<t$ with $n-k\ge t$ we have
\begin{equation}\label{eq:design}
 M_{n-k}(x)=0
       \quad\Longleftrightarrow\quad
             \ell_A(x)=0\quad\text{for every }|A|=k .
\end{equation}
To prove the forward implication, averaging shows that $D_x([n]\setminus W)=0$ whenever $|W|\le k$. By \eqref{eq:complement} and induction on $|W|$, all link sums of order at most $k$ are zero. Conversely, if the order-$k$ sums vanish, then for every $|A|=j\le k$,
\[
       0=\sum_{\substack{B\supseteq A\\|B|=k}}\ell_B(x)
                          =\binom{t-j}{k-j}\ell_A(x).
\]
The multiplier is positive. Applying \eqref{eq:complement} proves the reverse implication.

Thus zero discrepancy at this layer is equivalent to a simple design in which each $k$-set lies in exactly half as many red edges as there are $t$-sets through it. In particular all $\binom{n-j}{t-j}$ for $0\le j\le k$ must be even. By contrast, if $k\ge t$ and $n-k\ge t$, exact balance on every $(n-k)$-set would imply the vanishing of the individual edge signs by the forward argument. The stronger quantitative obstruction is Corollary~\ref{cor:weighted}.

\begin{example}[Six vertices and triples]
Take the vertices $\infty,0,1,2,3,4$ with arithmetic on the last five modulo five. Colour red the ten triples
\[
          \{\infty,i,i+1\},\qquad \{i,i+1,i+3\}
                    \qquad (i\in\mathbb Z/5\mathbb Z).
\]
Each pair involving $\infty$ occurs twice. Each consecutive pair of residues occurs once in each family, and each nonconsecutive pair occurs twice in the second family. Thus precisely two of the four triples through each pair are red. The criterion \eqref{eq:design} gives $B_4(6,3)=0$. At size three the count on one edge always has absolute value one.
\end{example}

\subsection{An exact formula for one omitted vertex}

Put $N=\binom nt$ and $R_1=\binom{n-1}{t-1}$. Then $B_n$ is the residue of $N$ modulo two, by choosing the number of red edges as close to $N/2$ as possible.

\begin{prop}\label{prop:last}
If $n>t$, then
\[
 B_{n-1}=
 \begin{cases}
 0,&N,R_1\text{ both even},\\
 1,&N,R_1\text{ of opposite parity},\\
 2,&N,R_1\text{ both odd}.
 \end{cases}
\]
\end{prop}

\begin{proof}
For any specified number of red edges there is a colouring in which the red degrees differ by at most one. Minimize the sum of their squares. If two vertices $i,j$ have respective red degrees $d_i\ge d_j+2$, then some red edge through $i$ missing $j$ becomes blue when $i$ is replaced by $j$. Otherwise the replacement injects those red edges into the red edges through $j$ missing $i$, contradicting $d_i>d_j$. Exchange the colours of the two edges related by this replacement. All other degrees remain unchanged and the sum of squares decreases by $2(d_i-d_j-1)>0$, a contradiction.

Choose $\lceil N/2\rceil$ red edges with such degrees. Write $W$ for the total signed sum and $s_i=2d_i-R_1$. Then $W=0$ or $1$ according to the parity of $N$. The $s_i$ have common parity $R_1$, differ by at most two and have mean $tW/n$. Deleting $i$ gives the sum $W-s_i$.

If $W=0$, the $s_i$ are all zero for even $R_1$ and belong to $\{-1,1\}$ for odd $R_1$. If $W=1$, the mean lies strictly between zero and one. For even $R_1$ the possible values are $0,2$, and for odd $R_1$ they are $-1,1$. This proves all three upper bounds. Opposite parity makes $\binom{n-1}t=N-R_1$ odd, giving the lower bound one. If both are odd, zero discrepancy is impossible by averaging up to size $n$. Since each test then has an even number of edges, the maximum absolute sum must be at least two.
\end{proof}

\subsection{Uniformity one}

For completeness, when $t=1$ the colouring is a partition of the vertices. A largest class has size at least $\lceil n/2\rceil$, so an $m$-set can contain at least $\min(m,\lceil n/2\rceil)$ vertices of a single colour. Splitting as evenly as possible attains the corresponding bound simultaneously. Thus
\[
        d_m=\min\{1,\ 2\lceil n/2\rceil/m-1\}.
\]
The interior values of $q_m$ occur for $m>\lceil n/2\rceil$, excluding $m=n$ if $n$ is even. These values increase strictly. The count is again linear, although the formulas involving $(t-1)^{-1}$ no longer apply.

\section{Further questions}

The two-sided estimates leave open the sharp constants even for sequences with $m/n$ tending to a point strictly inside $(0,1)$. For such sequences the crossing-edge argument only uses a fraction of the vertices. A sharper transfer would need to retain more of the interaction between the weights within the parts and the weights on transversals.

The jump count raises a different question. For $t\le m<n$ let $a_m$ be one if $q_m<q_{m+1}$ and $0<q_m<1/2$, and zero otherwise. Is there a limiting density for these indices as $n$ tends to infinity? The logarithmic product argument bounds the contribution of each individual change. It cannot distinguish between many small changes and a smaller number of nearly maximal ones at the scale of the constants in \eqref{eq:individual}.

Finally, the distribution in Theorem~\ref{thm:round} comes from compactness. An efficient construction with comparable hard bounds and row-space tails would yield an algorithmic version of the simultaneous upper bound in the sense of a random colouring successful with high probability. There are exponentially many induced counts, so even verifying all of them directly would involve a different computational issue. The distinction between producing a colouring and certifying its largest deviation is worth retaining in that question.

\end{document}